\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.8in]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\hmax}{H_k}

\title{Counterexamples to the balanced blow-up conjecture\\
for induced odd cycles in planar graphs}
\author{}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For every $k\ge3$ and $n\ge4k+2$, we construct a planar graph on $n$
vertices with more induced $(2k+1)$-cycles than the balanced blow-up
proposed by Savery and by Wang, Gy\H{o}ri and He. On $16$ vertices
our graph has $68$ induced seven-cycles and the balanced blow-up has $64$.
For fixed $k$, a second construction guarantees an excess of order
$n^{k-1}$ over the proposed count.
\end{abstract}

\section{The conjecture and a small counterexample}

In an induced cycle, the only edges between its vertices are the edges
of the cycle. We count each such vertex set once. For an integer $m\ge k$,
let $\hmax(m)$ be the product of $k$ positive integers that sum to $m$
and differ by at most one. On a $(2k+1)$-cycle choose $k$ pairwise
nonadjacent vertices. Replace each by an independent set, giving every
vertex in the set the original two neighbours. An induced cycle using
two vertices from one set must close after four edges through their two
common neighbours. To reach length $2k+1$, a cycle must therefore use one
vertex from each set and all $k+1$ vertices left in place. In the balanced
blow-up the set sizes differ by at most one, giving $\hmax(n-k-1)$ cycles.

Savery determined the exact maxima for induced four- and five-cycles
and classified the extremal planar graphs for sufficiently large orders
\cite[Theorems~1 and~2]{savery45}. Ghosh et al.\ independently
determined the five-cycle maximum \cite[Theorem~3]{ghosh5}.

In the four- and five-cycle paper, Savery
\cite[Conjecture~1 in print, Conjecture~3 on arXiv]{savery45}
proposed that the balanced blow-up maximizes the number of induced cycles
of each length at least six in planar graphs of sufficiently large order.
His separate six-cycle paper proves the length-six case and classifies
its extremal graphs \cite[Theorem~3]{savery6}.
Wang, Gy\H{o}ri and He \cite[Conjecture~2]{wang} stated the exact
prediction for odd lengths. Their Theorem~1 proves the proposed
value under the additional hypothesis that all shorter odd cycles
are forbidden. The graphs below contain triangles, so they address
the unrestricted conjectures.

\begin{theorem}\label{thm:main}
For every $k\ge 3$ and $n\ge 4k+2$, there is a simple planar graph
on $n$ vertices with more than $\hmax(n-k-1)$ induced copies of
$C_{2k+1}$. The construction gives $68$ such copies for $(k,n)=(3,16)$,
where $\hmax(12)=64$.
\end{theorem}

Figure~\ref{fig:witness} shows four two-edge paths between $b$ and $c$.
Each can be joined to any of the $17$ five-edge paths counted in
Section~\ref{sec:count}, giving $4\cdot17=68$ induced seven-cycles.
To get longer odd cycles, we lengthen the first path and keep the other
path at length five.

\section{Building the graph}

Start with a quadrilateral $abcd$ on the sphere. In one of the two
disks bounded by it, draw triangles $abg_1$ and $cdf_1$ along the
sides $ab$ and $cd$. The remaining face contains $g_1,a,d,f_1$ in
that cyclic order, up to reversal. Place $e_1$ in that face and draw
edges to those four vertices. For the second construction, do the same
in the other disk with fresh vertices $e_2,f_2,g_2$. Let $s\in\{1,2\}$
be the number of disks used.

Replace $ab$ by $p$ internally disjoint paths of length two and $cd$ by
$r$ such paths. To replace $bc$, first subdivide it into a path of
$k-2$ edges, adding $k-3$ vertices. Then replace its $i$th edge by $q_i$
internally disjoint paths of length two. We call this part of the graph
the chain between $b$ and $c$. The numbers $p,r,q_1,\ldots,q_{k-2}$
are positive integers. Each set of two-edge paths can be drawn in a
narrow strip along the edge it replaces. The strips meet only at common
endpoints, so the replacements preserve planarity. The graph has
\[
n=k+1+3s+p+r+\sum_i q_i.
\]
The remaining edges are $ad$ and, for each $1\le i\le s$,
\[
ag_i,\quad bg_i,\quad cf_i,\quad df_i,\quad
ae_i,\quad de_i,\quad e_if_i,\quad e_ig_i.
\]

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.0109cm,y=0.0087cm,vertex/.style={circle,fill,inner sep=1.6pt}]
  \coordinate (a) at (0,0);
  \coordinate (b) at (0,200);
  \coordinate (c) at (400,200);
  \coordinate (d) at (400,0);
  \coordinate (g) at (-140,130);
  \coordinate (f) at (540,130);
  \coordinate (e) at (200,-270);
  \coordinate (x1) at (-37,100);
  \coordinate (x2) at (0,100);
  \coordinate (x3) at (37,100);
  \coordinate (y1) at (200,138);
  \coordinate (y2) at (200,175);
  \coordinate (y3) at (200,212);
  \coordinate (y4) at (200,249);
  \coordinate (z1) at (379,100);
  \coordinate (z2) at (421,100);
  \draw (a)--(d);
  \draw (a)--(g);
  \draw (b)--(g);
  \draw (c)--(f);
  \draw (d)--(f);
  \draw (a)--(e);
  \draw (d)--(e);
  \draw (e)--(f);
  \draw (e)--(g);
  \draw (a)--(x1);
  \draw (b)--(x1);
  \draw (a)--(x2);
  \draw (b)--(x2);
  \draw (a)--(x3);
  \draw (b)--(x3);
  \draw (b)--(y1);
  \draw (c)--(y1);
  \draw (b)--(y2);
  \draw (c)--(y2);
  \draw (b)--(y3);
  \draw (c)--(y3);
  \draw (b)--(y4);
  \draw (c)--(y4);
  \draw (c)--(z1);
  \draw (d)--(z1);
  \draw (c)--(z2);
  \draw (d)--(z2);
  \node[vertex,label=below left:$a$] at (a) {};
  \node[vertex,label=above left:$b$] at (b) {};
  \node[vertex,label=above right:$c$] at (c) {};
  \node[vertex,label=below right:$d$] at (d) {};
  \node[vertex,label=left:$g_1$] at (g) {};
  \node[vertex,label=right:$f_1$] at (f) {};
  \node[vertex,label=below:$e_1$] at (e) {};
  \node[vertex] at (x1) {};
  \node[vertex] at (x2) {};
  \node[vertex] at (x3) {};
  \node[vertex] at (y1) {};
  \node[vertex] at (y2) {};
  \node[vertex] at (y3) {};
  \node[vertex] at (y4) {};
  \node[vertex] at (z1) {};
  \node[vertex] at (z2) {};
\end{tikzpicture}
\caption{The $16$-vertex example. Each of the four two-edge paths in the
chain between $b$ and $c$ lies on $17$ induced seven-cycles.}
\label{fig:witness}
\end{figure}

\section{Counting the induced cycles}
\label{sec:count}

Choosing one two-edge path at each step along the chain gives
$Q=\prod_i q_i$ induced paths from $b$ to $c$, each of length $2k-4$.
To close an induced $(2k+1)$-cycle, we join such a path to a five-edge
path outside the chain. The table lists the internal vertices of these
five-edge paths in order from $b$ to $c$. Here $x$ is any internal
vertex of a path replacing $ab$, and $z$ is any internal vertex of a
path replacing $cd$. The indices $i,j$ range from $1$ to $s$.
\begin{center}
\begin{tabular}{@{}llr@{}}
\hline
Internal vertices & Restriction & Number \\
\hline
$x,a,d,z$ & & $pr$ \\
$x,a,d,f_j$ or $x,a,e_j,f_j$ & & $2sp$ \\
$g_i,a,d,z$ or $g_i,e_i,d,z$ & & $2sr$ \\
$g_i,a,d,f_j$ & & $s^2$ \\
$g_i,a,e_j,f_j$ or $g_i,e_i,d,f_j$ & $i\ne j$ & $2s(s-1)$ \\
\hline
\end{tabular}
\end{center}
Each listed path is induced. For example, in the last row the path through
$g_i,a,e_j,f_j$ uses $i\ne j$ to avoid the chord $g_ie_i$. The other
path in that row needs $i\ne j$ to avoid $e_if_i$. The two paths share
only $b$ and $c$, and no edge joins an internal vertex of one path to
an internal vertex of the other. Their union is therefore an induced
cycle. Its vertices inside and outside the chain determine the two
paths, so we can multiply $Q$ by the sum of the last column. This gives
at least
\begin{equation}\label{eq:count}
Q\big((p+2s)(r+2s)-s(s+2)\big)
\end{equation}
induced copies of $C_{2k+1}$.

For one disk the count is exact. The internal vertex of a two-edge
replacement path has degree two, so a cycle containing it uses the
whole path. Using two replacements with the same endpoints would
close a four-cycle. Thus an induced cycle of length at least seven
that uses an edge of the chain must continue along it all the way
between $b$ and $c$. If the cycle avoids the chain, its only remaining way through $b$ is
$a,x,b,g_1$, which has the chord $ag_1$. At $c$ the chord $df_1$
gives the same obstruction. With $b$ and $c$ excluded, only
$a,d,e_1,f_1,g_1$ can lie on a cycle, since every $x$ needs $b$ and
every $z$ needs $c$.

It remains to check that the table lists all five-edge paths outside
the chain when $s=1$. A path through $x$ starts $b,x,a$, and a path
through $z$ ends $d,z,c$. If both are used, the edge between $a$ and $d$
completes the path. With only $x$, the path must reach $f_1$ from $a$ in
two edges, through $d$ or $e_1$. The case with only $z$ follows by
symmetry. If neither is used, the path must start through $g_1$ and end
through $f_1$. A three-edge path between them through $e_1$ would have
a chord because $e_1$ is adjacent to both. The only remaining route
between them is $g_1,a,d,f_1$.

In Figure~\ref{fig:witness}, $s=1$, $p=3$, $r=2$, and $q_1=4$.
The table gives $6+6+4+1=17$ five-edge paths, hence exactly
$4\cdot17=68$ induced seven-cycles.

\section{Beating the proposed count}

For the construction using one disk, put $A=p+2$ and $B=r+2$, so
\eqref{eq:count} becomes $Q(AB-3)$. Choose
$A,B,q_1,\ldots,q_{k-2}$ to differ by at most one and sum to $n-k$,
taking $A$ and $B$ to be the two largest. Because $n-k\ge 3k+2$,
all entries are at least three and $B\ge4$. Subtracting one from the
largest entry $A$ keeps the entries within one of each other and
reduces their sum to $n-k-1$. The count exceeds the proposed value by
\[
Q(AB-3)-Q(A-1)B=Q(B-3)>0.
\]
This proves Theorem~\ref{thm:main}.

\newpage
\section{A larger bound from two disks}

Now write $A=p+4$, $B=r+4$, so that the
sum of $A,B,q_1,\ldots,q_{k-2}$ is $n-k+1$. Suppose first that
$4k+3\le n\le5k$. The balanced product at sum $n-k-1$ has at least
two factors equal to four, with all other factors in $\{3,4\}$.
Increase two such factors to $A=B=5$ and use the rest as the $q_i$.
The bound in \eqref{eq:count} is $17Q$, and the proposed
count is $16Q$.

For $n\ge 5k+1$ choose the entries balanced at sum $n-k+1$ with
$A,B$ the two largest. Now $B\ge5$. Subtract one from $A$, then one
from $B$, which is still a largest entry. Each subtraction keeps the
entries balanced. Thus the proposed count is $Q(A-1)(B-1)$, and the
construction exceeds it by at least
\[
Q\bigl(AB-8-(A-1)(B-1)\bigr)=Q(A+B-9)>0.
\]
Subtracting one from $A$ alone gives the product $\hmax(n-k)=Q(A-1)B$.
When $n\ge9k+1$ we have $B\ge9$, so $Q(AB-8)$ also exceeds
$\hmax(n-k)$ by $Q(B-8)>0$. This improves the first lower bound.

\begin{corollary}
For each $k\ge3$ there is a constant $C_k>0$ such that, for every
$n\ge5k+1$, some planar graph on $n$ vertices has at least
\[
\hmax(n-k-1)+2(n/k)^{k-1}-C_k n^{k-2}
\]
induced cycles of length $2k+1$.
\end{corollary}

\begin{proof}
The construction using both disks exceeds the proposed count by at least
$Q(A+B-9)$. Each of the $k$ balanced entries differs from $n/k$
by a bounded amount. Hence $A+B-9=2n/k+O_k(1)$ and
$Q=(n/k)^{k-2}+O_k(n^{k-3})$. Their product is
$2(n/k)^{k-1}+O_k(n^{k-2})$, which gives the stated bound.
\end{proof}

For fixed $k$, both lower bounds have leading term $(n/k)^k$.
The bounds of Heath, Martin and Wells \cite[Theorem~1.1]{hmw} on all
$(2k+1)$-cycles give an $O_k(n^k)$ upper bound on induced counts.
Thus the unrestricted induced maximum has order $n^k$. Its exact
value remains open.

\section*{AI disclosure}

The research, proofs, manuscript, and figure were entirely AI-generated.
No human has reviewed this work.
DeepSeek V4.1 Flash agents run through Open Math OS found the initial
construction. Further AI analysis extended it to all odd lengths,
developed the counting and balancing arguments, and tested a second
embedding. OpenAI Codex wrote the manuscript and checked the cited
conjectures against their source texts.

\end{document}